\documentclass[a4paper,11pt]{article}
\usepackage{hyperref}
\hypersetup{
    pdftitle={A linear bound for connectivity keeping paths in k-connected digraphs},
    colorlinks=true,
    linktoc=all,
    linkcolor=red,
    citecolor=blue,
    urlcolor=black,
}
\usepackage{graphicx}
\usepackage{amsmath,amssymb,amsfonts,amsthm,graphics,enumitem}
\usepackage{latexsym, bm}
\usepackage{multicol}
\usepackage{comment}
\usepackage{indentfirst}

\usepackage{setspace}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}{Lemma}[section]
\newtheorem{claim}{Claim}

\newtheorem{proposition}{Proposition}[section]

\newtheorem{conjecture}{Conjecture}[section]

\newcommand{\ignore}[1]{}

\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\begin{document}
\begin{spacing}{1}
\date{}
\title{A linear bound for connectivity keeping paths\\ in $k$-connected digraphs\thanks{The work is supported by NSFC(12671401). E-mail: menghanma664@163.com (M. Ma), qliu@fzu.edu.cn (Q. Liu), 1519036064@qq.com (L. Zhang), yhong@fzu.edu.cn (Y. Hong), hujinze@fzu.edu.cn
(J. Hu).}}

\author{Menghan Ma$^a$, Qinghai Liu$^{a,c}$\footnote{Corresponding author.}, Liping Zhang$^{a}$, Yanmei Hong$^{b,c}$, Jinze Hu$^{a}$\\[1mm]
{\small \it
$^a$Center for Discrete Mathematics, Fuzhou University, Fuzhou, Fujian, 350108 China}\\
{\small \it
$^b$School of Mathematics and Statistics, Fuzhou University, Fuzhou, Fujian, 350108 China}\\
{\small \it
$^c$Key Laboratory for Operations Research and Cybernetics of Fujian Universities}
}
\maketitle
\vspace{-2\baselineskip}

\begin{abstract}
Let $k,m$ be positive integers. Mader conjectured that every $k$-connected digraph $D$ with minimum semi-degree $\delta(D)\geq 2k+m-1$ contains a dipath $P$ of order $m$ such that $D-V(P)$ is $k$-connected. In this paper, we prove that the minimum semi-degree condition $\delta(D)\geq 15k+33m-32$ suffices.
\medskip

\end{abstract}

\section{Introduction}
All graphs and digraphs considered here are finite. Graphs are simple and digraphs have neither loops nor parallel arcs. Two opposite arcs are allowed. We refer to the book \cite{Bondy} for any undefined notation and terminology in the following.

Which subgraphs can be deleted from a $k$-connected graph while preserving $k$-connectivity? For a fixed $k$, a subgraph $H$ of a $k$-connected graph $G$ is {\it removable} in $G$ if $G-V(H)$ is $k$-connected. Following Mader \cite{Mader1}, we regard $K_1$ as $1$-connected. Let $\delta(G)$ denote the minimum degree of $G$.

For a single vertex, Chartrand, Kaugars and Lick \cite{Chartrand} showed in 1972 that minimum degree at least $\left\lfloor\frac{3k}{2}\right\rfloor$ suffices. In 2008, Fujita and Kawarabayashi \cite{Fujita} proved that every $k$-connected graph $G$ with $\delta(G)\geq\left\lfloor\frac{3k}{2}\right\rfloor+2$ contains a removable edge. They further asked whether an additive term depending only on $m$ suffices to guarantee a removable connected subgraph of order $m$. Following Mader \cite{Mader1}, let $f_k(m)$ be the least non-negative integer, if it exists, such that every $k$-connected graph $G$ with $\delta(G)\geq\left\lfloor\frac{3k}{2}\right\rfloor+f_k(m)-1$ contains a removable connected subgraph of order $m$.

Mader \cite{Mader1} answered this question by finding a removable path of order $m$ under the condition ${\delta(G)\geq\left\lfloor\frac{3k}{2}\right\rfloor+m-1}$. Together with the examples in \cite{Fujita,Mader1}, this gives $f_k(m)=m$. Moreover, if $\kappa(G)\geq k+1$, then any prescribed vertex of $G$ can be chosen as an endvertex of such a path \cite[Theorem~2]{Mader1}.

Mader \cite{Mader1} further conjectured that the same minimum degree condition suffices for every prescribed tree $T$ of order $m$. Diwan and Tholiya \cite{Diwan} proved the case $k=1$. For $k=2$, Tian, Meng, Lai and Xu \cite{Tian1} verified the conjecture for stars and double-stars, and Lu and Zhang \cite{Lu} extended the result to trees of diameter at most four. Hasunuma and Ono \cite{Hasunuma2} proved it for trees with at most five internal vertices, and Hong, Liu, Lu and Ye \cite{HongLLY} settled the cases of caterpillars and spiders. In 2022, Hong and Liu \cite{HongLiu} settled the cases $k=2$ and $k=3$ for all trees.

For arbitrary $k$, Mader \cite{Mader2} obtained the minimum degree bound $2(k+m-1)^2+m-1$, which Liu, Ying and Hong \cite{LYH} reduced to $3k+4m-6$. For trees obtained from a path by adding a leaf at any one of its vertices, Ma, Liu, Zhang and Hong \cite{Ma} proved the conjectured bound. In a recent preprint, Liu and Ning \cite{LN} proved Mader's conjecture for $k\geq2$ and showed that the bound is best possible for each $T$.

For a tree $T$ with bipartition $(X,Y)$, Luo, Tian and Wu \cite{Luo} conjectured that $\delta(G)\geq k+\max\{|X|,|Y|\}$ guarantees a removable copy of $T$ in a $k$-connected bipartite graph $G$. For paths of order $m$, Fujita \cite{Ftriangle} obtained the bound $k+\left\lceil\frac{m+1}{2}\right\rceil$ for $k$-connected triangle-free graphs. Ma, Liu, Zhang and Hong \cite{Ma2} obtained the bound $k+\left\lceil\frac{m}{2}\right\rceil$. This improves Fujita's bound by one for even $m$ and settles the conjecture of Luo, Tian and Wu for all paths. They also obtained the bound $k+\max\{|X|,|Y|\}$ for pendant extensions of paths in triangle-free graphs.

We now consider the corresponding problem for digraphs. For a digraph $D$, let $V(D)$ and $A(D)$ denote its {\it vertex set} and {\it arc set}, respectively. For $U\subseteq V(D)$, we write $D[U]$ for the subdigraph induced by $U$ and $D-U$ for the digraph obtained by deleting $U$. For a digraph $D$ of order at least two, the {\it connectivity} $\kappa(D)$ is the minimum size of a set $S\subseteq V(D)$ for which $D-S$ is not strongly connected or is trivial. We say that $D$ is {\it $k$-connected} if $\kappa(D)\geq k$. A subdigraph $H$ of a $k$-connected digraph $D$ is {\it removable} in $D$ if $D-V(H)$ is $k$-connected. Let $\delta^+(D)$ and $\delta^-(D)$ denote the minimum outdegree and the minimum indegree of $D$, respectively. The {\it minimum semi-degree} of $D$ is $\delta(D)=\min\{\delta^+(D),\delta^-(D)\}$. A {\it dipath} of order $m$ is a directed path with $m$ vertices.

Suppose that $D$ is obtained from a graph $G$ by replacing each edge by two opposite arcs. Clearly, $\delta(D)=\delta(G)$ and, for each $U\subsetneq V(D)$, $D-U$ is strongly connected if and only if $G-U$ is connected. Thus, for $k\geq2$, Mader's path theorem gives a removable dipath of order $m$ in every $k$-connected symmetric digraph $D$ with $\delta(D)\geq\left\lfloor\frac{3k}{2}\right\rfloor+m-1$.

For general digraphs, even the case $m=1$ requires a larger bound. In 1991, Mader \cite{Mader0} proved that every $k$-connected digraph $D$ with $\delta(D)\geq 2k$ contains a removable vertex. If $D$ is an {\it oriented graph}, that is, if $D$ contains no two opposite arcs, then $\left\lfloor\frac{3k+1}{2}\right\rfloor$ suffices. Both bounds are best possible.

We state the following two conjectures of Mader in terms of the order of a dipath.

\begin{conjecture}[\upshape Mader]\label{oriented}
Let $k$ be a positive integer and let $r$ be a non-negative integer. Every $k$-connected oriented graph $D$ with $\delta(D)\geq\left\lfloor\frac{3k+1}{2}\right\rfloor+r$ contains a removable dipath of order $2r+1$.
\end{conjecture}

\begin{conjecture}[\upshape Mader \cite{Mader2}]\label{Mad}
For all positive integers $k,m$, every $k$-connected digraph $D$ with $\delta(D)\geq 2k+m-1$ contains a removable dipath of order $m$.
\end{conjecture}

Conjecture \ref{Mad} was stated as Conjecture~2 in \cite{Mader2} and as Conjecture~7 in the survey of Tian and Meng \cite{Tian3}. To see how the bound arises, suppose that $\delta(D)\geq 2k+m-1$. Since the deletion of a vertex decreases the minimum semi-degree by at most one, we can apply Mader's result \cite{Mader0} successively $m$ times to obtain a set $U$ of $m$ vertices such that $D-U$ is $k$-connected. The difficulty is to choose $U$ so that $D[U]$ contains a dipath of order $m$.

For $k=1$, Mader \cite{Mader2} verified Conjecture \ref{Mad} for $m=2$ and showed that $\delta(D)\geq2m$ suffices for arbitrary $m$. Tian, Lai, Xu and Meng \cite{Tian2} considered oriented trees in strongly connected digraphs. Under the condition $\delta(D)\geq m+1$, they obtained a removable in-star or out-star of order $m$. For each $r,s\geq1$ with $r+s=m-2$, they also obtained a removable double-star with $r$ and $s$ leaves at its two centers in one of three specified orientations.

Recently, Chu, Park and Ryu \cite{CPR} reduced Mader's bound $2m$ for dipaths to $m+1$, confirming Conjecture \ref{Mad} for $k=1$. In their proof, they choose a dipath $P$ of order $m$ and a strong component $H$ of $D-V(P)$ such that $|V(H)|$ is as large as possible. They then show that $H=D-V(P)$. For the problem of deleting arcs, they proved that for $m\geq2$, every strongly connected digraph $D$ with $\delta(D)\geq\max\{2,m-1\}$ contains a dipath $P$ of order $m$ such that $D-A(P)$ is strongly connected.

As observed by Mader \cite{Mader2}, the minimum semi-degree bound in Conjecture \ref{Mad} is best possible for all $k,m$. Indeed, let $X_1,X_2,X_3,X_4$ be four pairwise disjoint vertex sets with $|X_1|=|X_3|=k$ and $|X_2|=|X_4|=k+m-1$. Let $D[X_i]$ be a complete symmetric digraph for each $i$. Add all arcs from $X_i$ to $X_{i+1}$ for $1\leq i\leq4$, where $X_5=X_1$, and add no other arcs. Deleting fewer than $k$ vertices leaves a vertex in each $X_i$, while deleting $X_1$ destroys strong connectivity. Thus $\kappa(D)=k$. Each vertex has both indegree and outdegree $2k+m-2$.

Let $P$ be a dipath of order $m$ in $D$. If $P$ meets $X_1$, then $|X_1\setminus V(P)|\leq k-1$ and both $X_2\setminus V(P)$ and $X_4\setminus V(P)$ are nonempty. Deleting $X_1\setminus V(P)$ from $D-V(P)$ leaves no dipath from $X_4\setminus V(P)$ to $X_2\setminus V(P)$. The same argument applies if $P$ meets $X_3$. Otherwise, $P$ is contained in $D[X_2]$ or $D[X_4]$, say $D[X_2]$. Then $X_2\setminus V(P)$ has size $k-1$ and meets every dipath from $X_1$ to $X_3$ in $D-V(P)$. Hence $\kappa(D-V(P))<k$ in either case.

A natural question is whether a minimum semi-degree condition depending only on $k$ and $m$ suffices to guarantee a removable dipath of order $m$. In this paper, we answer this question in the affirmative by proving the following theorem.

\begin{theorem}\label{mainresult}
Let $k,m$ be positive integers. Every $k$-connected digraph $D$ with minimum semi-degree at least ${15k+33m-32}$ contains a dipath $P$ of order $m$ such that $\kappa(D-V(P))\geq k$.
\end{theorem}

Let $g_k(m)$ be the least non-negative integer $d$ such that every $k$-connected digraph $D$ with $\delta(D)\geq d$ contains a removable dipath of order $m$. By the above example and Theorem \ref{mainresult}, $2k+m-1\leq g_k(m)\leq 15k+33m-32$. Thus $g_k(m)=\Theta(k+m)$. Whether $g_k(m)=2k+m-1$ holds in general remains open.

We now give the main idea of the proof. Let $p=k+m-1$. If $P$ is a dipath of order $m$ and $S'$ is a cutset of $D-V(P)$ of size less than $k$, then $S'\cup V(P)$ is a cutset of $D$ of size at most $p$. By considering all separations of order at most $p$, we reduce the problem to finding a dipath in a prescribed subdigraph of an auxiliary digraph $K$ whose deletion preserves $p$ vertex disjoint dipaths from $L$ to $S$ (see Proposition \ref{prop:exit}). The pairing of the endvertices may change.

The main difficulty is to keep all $p$ dipaths. We take two copies of a linkage and rearrange them by a minimum cost flow. In this way we obtain two linkages of order $p$ and a set $Y'$ in which they have no vertex in common. Each of their dipaths meets $Y'$ in at most one subdipath. If one of these subdipaths has order at least $m$, the other linkage gives the assertion. Otherwise the first linkage uses at most $p(m-1)$ vertices in $Y'$.

We then reduce the order of a possible counterexample by replacing certain dipaths by single vertices. By recording where each arc enters the corresponding dipath, we can recover the dipath to be deleted and the linkage simultaneously. In the smaller digraph, we use a minimal nonempty set attaining equality in Menger's theorem to change the last part of a linkage dipath or to extend the dipath to be deleted.

The rest of this paper is organized as follows. In Section \ref{preliminaries}, we give some notation and preliminary lemmas. In Section \ref{sec:reduce}, we prove Theorem \ref{mainresult} by using Theorem \ref{linkage}. Section \ref{sec:linkproof} is devoted to the proof of Theorem \ref{linkage}.

\section{Preliminaries}\label{preliminaries}
For $x\in V(D)$, its outdegree and out-neighborhood in $D$ are denoted by $d_D^+(x)$ and $N_D^+(x)$, respectively. For $X\subseteq V(D)$, let $N_D^+(X)=(\bigcup_{x\in X}N_D^+(x))\setminus X$. Define $d_D^-(x)$, $N_D^-(x)$ and $N_D^-(X)$ similarly. For a subdigraph $H$ of $D$, write $|H|=|V(H)|$. Whenever a subdigraph occurs in a set intersection or union, it is identified with its vertex set. For a positive integer $a$, let $[a]=\{1,2,\cdots,a\}$ and let $[0]=\emptyset$.

Let $P=v_1v_2\cdots v_s$ and $Q=u_1u_2\cdots u_t$ be two vertex disjoint dipaths with $v_su_1\in A(D)$. We use $PQ$ to denote the dipath $v_1v_2\cdots v_su_1u_2\cdots u_t$. For $x,y\in V(P)$ with $x$ preceding $y$, we use $P[x,y]$ to denote the subdipath of $P$ from $x$ to $y$, and write $P[x,x]=x$.

For $A,B\subseteq V(D)$, a family of vertex disjoint dipaths from $A$ to $B$ is called an {\it $(A,B)$-linkage}. Its order is the number of dipaths in it. The pairing of the ends is not prescribed, and internal vertices may belong to $A\cup B$. A vertex of $A\cap B$ may itself form a dipath. We call a linkage {\it full} if its order equals both $|A|$ and $|B|$. Let $\lambda_D(A,B)$ denote the maximum order of an $(A,B)$-linkage. By Menger's theorem, $\lambda_D(A,B)$ is the minimum cardinality of a set of vertices meeting every dipath from $A$ to $B$. Here and below, we write $\lambda_{D-X}(A,B)$ for $\lambda_{D-X}(A\setminus X,B\setminus X)$.

\begin{theorem}\label{linkage}
Let $p\geq m\geq1$ be integers and let $A,B\subseteq V(G)$ with $|A|=|B|=\lambda_G(A,B)=p$. Let $\emptyset\neq Y\subseteq V(G)$. If $\delta^+(G[Y])\geq10p+13m-9$, then there exists a dipath $P$ of order $m$ in $G[Y]$ such that $\lambda_{G-V(P)}(A,B)=p$.
\end{theorem}

We shall often change the pairing of the endvertices of some subdipaths. In the following lemma, $Q$ consists of the vertices to be deleted in $Y$. We may also have to avoid a set $Z$ outside $Y$.

\begin{lemma}\label{lem:splice}
Let $P_1,\cdots,P_b$ be an $(A,B)$-linkage in $G$. Let $Y\subseteq V(G)$ and suppose that precisely $P_1,\cdots,P_s$ meet $Y$. For each $i\in[s]$, suppose that $P_i\cap Y$ consists of the vertices of a subdipath $P_i[x_i,y_i]$. Put $I=\{x_i:i\in[s]\}$ and $J=\{y_i:i\in[s]\}$. Let $Q\subseteq Y$ and let $Z\subseteq V(G)\setminus Y$ be disjoint from all the $P_i$. If $\lambda_{G[Y]-Q}(I,J)=s$, then $\lambda_{G-(Q\cup Z)}(A,B)\geq b$.
\end{lemma}
\begin{proof}
For $i\in[s]$, write $P_i=L_iP_i[x_i,y_i]R_i$, where $L_i$ and $R_i$ lie outside $Y$ and either may be empty. For each dipath from $x_i$ to $y_j$ of a full $(I,J)$-linkage in $G[Y]-Q$, join $L_i$ to its beginning and $R_j$ to its end, using the original arcs entering $x_i$ and leaving $y_j$ whenever needed. Each prefix and each suffix is used exactly once. All these parts are pairwise disjoint and avoid $Y\cup Z$. Thus the new dipaths together with $P_{s+1},\cdots,P_b$ give the desired linkage.
\end{proof}

\begin{lemma}\label{lem:local}
Let $c\in\{1,2\}$, $|A|=|B|=\lambda_G(A,B)=q$ and $\emptyset\neq Y\subseteq V(G)$. If $\delta^+(G[Y])>(2c-1)q$, then there exist a nonempty set $Y'\subseteq Y$ and $c$ full $(A,B)$-linkages in $G$ satisfying the following conditions.
\begin{enumerate}[label=(\roman*),itemsep=0pt,topsep=2pt]
\item Each $v\in Y'$ has at most $(2c-1)q$ out-neighbors in $Y\setminus Y'$.
\item Each linkage dipath meets $Y'$ in at most one subdipath. All these subdipaths, taken over the $c$ linkages, are vertex disjoint.
\end{enumerate}
\end{lemma}
\begin{proof}
If $q=0$, take $Y'=Y$ and empty linkages. Suppose $q\geq1$. Split each vertex $v$ into $v^-$ and $v^+$ and add $c$ parallel arcs from $v^-$ to $v^+$, each of capacity one. If $v\in Y$, give one of them cost zero and the others cost one. Otherwise give all of them cost one. Replace every arc $uv$ by $u^+v^-$, join a new source to each $a^-$, $a\in A$, and join each $b^+$, $b\in B$, to a new sink. Each arc other than a splitting arc has capacity $cq+1$ and cost zero.

Taking $c$ copies of an $(A,B)$-linkage of order $q$ gives a flow of value $cq$. Among the integral flows of this value choose one of minimum cost. Since all costs are nonnegative, we can remove circulations without increasing the cost. We may decompose the resulting flow into $c$ flows of value $q$ with unit vertex capacities. This is immediate for $c=1$. For $c=2$, combine parallel splitting arcs for the moment and let $f$ be the flow. On each arc $e$ prescribe the lower and upper bounds $\floor{f(e)/2}$ and $\ceil{f(e)/2}$. The flow $f/2$ is feasible. By the integrality theorem for flows with integral bounds, there is an integral flow $g$ of value $q$ satisfying the same bounds. Both $g$ and $f-g$ use each vertex at most once. Decomposing these flows into dipaths and assigning the used splitting arcs back to their traversals gives the required two linkages. The combined support has no directed cycle since we removed circulations.

In particular, no arc of capacity $cq+1$ is saturated. Let $a(v)$ denote the amount of flow through $v$. The residual network has no negative cost directed cycle, since otherwise we could decrease the cost. Add a new vertex with an arc of cost zero to each vertex of the residual network and let $\pi$ denote the distance from this vertex. For any residual arc $xy$ of cost $b$, $\pi(y)\leq\pi(x)+b$. Thus $\pi(v^-)\leq\pi(u^+)$ for each $uv\in A(G)$, with equality on every used arc, since the reverse arc is also present. The potential is nondecreasing along each unit dipath. Indeed, at a used vertex $\pi(v^+)\geq\pi(v^-)$ by the reverse splitting arc, with strict inequality if $v\notin Y$ or $a(v)\geq2$. If $v\in Y$ is unused, then $\pi(v^+)\leq\pi(v^-)$.

Let $\alpha=\min\{\pi(v^+)\mid v\in Y\}$ and $Y'=\{v\in Y\mid \pi(v^+)=\alpha,\ a(v)\leq1\}$. Take $v\in Y$ with $\pi(v^+)=\alpha$. For every $z\in N_G^+(v)\cap(Y\setminus Y')$, we have $\pi(z^-)\leq\alpha\leq\pi(z^+)$. If $\pi(z^+)>\alpha$, then $z$ is used, and each unit dipath contains at most one such vertex. Otherwise $a(z)\geq2$ and $\pi(z^-)<\alpha=\pi(z^+)$. Each unit dipath contains at most one vertex of the latter type, and each such vertex belongs to at least two unit dipaths. Hence there are at most $cq+cq/2$ such out-neighbors in all, and at most $q$ if $c=1$. As $\delta^+(G[Y])>(2c-1)q$, we have $Y'\neq\emptyset$ and (i) holds.

Between two vertices of $Y'$ on the same unit dipath the potential cannot increase. Therefore every intermediate vertex belongs to $Y'$ and each unit dipath meets $Y'$ in at most one subdipath. These subdipaths are vertex disjoint since $a(v)\leq1$ on $Y'$. This proves (ii).
\end{proof}

The following lemma will be used in two network constructions. In a network, let $c(X)$ denote the sum of the capacities of the arcs from $X$ to its complement. We say that such an arc crosses the cut with left side $X$.

\begin{lemma}\label{red:cuts}
Let $h_1,\cdots,h_t$ be $t\geq2$ specified vertices, called representatives, of a network with positive capacities. Consider all cuts having representatives on both sides. Let $\lambda\geq0$ and suppose that each such cut has capacity at least $\lambda$. Assign each $h_i$ a sign $+$ or $-$. Let $d_i$ count the distinct unit arcs entering $h_i$ if its sign is $+$, or leaving $h_i$ otherwise, which cross a cut of capacity $\lambda$ in this family. Then $\min_i d_i\leq\lambda$.

In the fixed sink case consider instead all cuts with a specified vertex $z$ on the right and at least one representative on the left. Suppose that each has capacity at least $\lambda$ and that all signs are positive. Then the corresponding counts satisfy $\sum_i d_i\leq(t-1)\lambda$.
\end{lemma}
\begin{proof}
Call a cut of capacity $\lambda$ in the family {\it tight}. For each arc in question choose one tight cut which it crosses. We first explain the replacements for the case of representatives on both sides. Let $I=\{2,\cdots,t\}$. For each chosen cut take the set $C\subseteq I$ of indices of representatives on the side opposite $h_1$. Call $C$ a left set or a right set according to this side.

Suppose that two such sets intersect and neither contains the other. Replace the actual left sides $X,Y$ by $X\cap Y,X\cup Y$. The new index sets are the intersection and union for two sets of the same type, and the two differences otherwise. Thus both new cuts are allowed. By submodularity, $2\lambda=c(X)+c(Y)\geq c(X\cap Y)+c(X\cup Y)\geq2\lambda$. Since the first inequality holds for each arc, every arc crosses the same number of cuts as before. For different types the sum of the sizes of the index sets strictly decreases. For the same type this sum is unchanged and the sum of the squares of the sizes increases. Thus after finitely many replacements any two index sets are disjoint or one contains the other.

In the fixed sink case perform the same replacements, now recording the indices on the left. The intersection contains a representative and the union misses $z$, so both cuts are allowed and the argument for two sets of the same type applies.

Let $T=[t]$ and let $\mathcal L$ consist of the actual sets of indices on the left in the remaining cuts. In the first case, for $A,B\in\mathcal L$, either one contains the other, or $A\cap B=\emptyset$, or $A\cup B=T$. In the fixed sink case, two such sets are disjoint or one contains the other. For $A\in\mathcal L$, let $X_A$ and $Y_A$ be the largest and smallest tight left sides, respectively, having precisely the representatives indexed by $A$ on the left. They exist by submodularity. Moreover, $A\subseteq B$ implies $X_A\subseteq X_B$ and $Y_A\subseteq Y_B$, by taking the intersection and union of the corresponding sides. A counted arc entering a representative and crossing a remaining cut with index set $A$ also crosses $X_A$. For an arc leaving a representative we can similarly use $Y_A$.

Let $\emptyset\neq P\subseteq T$, where we allow $P=T$ only in the fixed sink case. We show that at most $\lambda(|P|-1)$ distinct unit arcs with heads among $\{h_i:i\in P\}$ cross cuts with left sides $X_A$, $A\subseteq P$. Only proper subsets $A$ of $P$ matter. Let $B_1,\cdots,B_r$ be the maximal such members of $\mathcal L$. If $r=0$, there is nothing to prove. The $B_j$ are pairwise disjoint. By induction on $|P|$, the arcs with heads indexed by $B_j$ and witnesses $A\subseteq B_j$, summed over all $j$, contribute at most $\sum_{j=1}^r\lambda(|B_j|-1)$. Each remaining arc crosses some $X_{B_j}$ and has its head outside $X_{B_j}$, by nesting. These arcs contribute at most $r\lambda$, which suffices if the $B_j$ do not cover $P$. Otherwise their heads lie in $\bigcup_j X_{B_j}$. Each arc leaving this union leaves at least one of its members. As the union has left index set $P$, the remaining contribution is at most $\sum_j c(X_{B_j})-c(\bigcup_j X_{B_j})\leq(r-1)\lambda$. This proves the assertion, and gives the fixed sink case by taking $P=T$.

We now consider the first case. Suppose that both signs occur. Call $C\in\mathcal L$ mixed if $C$ contains a negative index and $T\setminus C$ contains a positive one. If no such $C$ exists, each arc counted at a positive representative crosses some $X_A$ with all indices in $A$ positive. Taking $P$ to be the set of all positive indices proves the result by the preceding assertion.

Otherwise, among the two sides of all mixed sets choose one of minimum cardinality. Reversing the arcs, interchanging left and right and changing all signs if necessary, we may assume that the chosen side is $W=T\setminus C$ for some mixed $C$. Such a reversal preserves the counts and the stated relations among the index sets. Put $P=\{i\in W:h_i\text{ has sign }+\}$. Consider an arc counted at a representative indexed by $P$ and a remaining cut witnessing it, with left index set $A$. If $A\subseteq C$, the arc crosses $X_C$, giving at most $\lambda$ such arcs in all. If $C\subsetneq A$, then $A$ is mixed with a smaller right side, a contradiction. Also $A\cup C\neq T$ since the head is on the right. Thus in the remaining case $A\subsetneq W$. It contains no negative index, for otherwise it is mixed with a smaller left side. Hence $A\subseteq P$. The assertion gives $\sum_{i\in P}d_i\leq\lambda+\lambda(|P|-1)=\lambda|P|$.

Finally assume that all signs are positive, reversing if necessary. We may assume that $\mathcal L\neq\emptyset$. For any maximal $C\in\mathcal L$ put $W=T\setminus C$. Every remaining cut witnessing an arc counted at a representative indexed by $W$ has left index set contained in $C$ or in $W$. As above, $\sum_{i\in W}d_i\leq\lambda|W|$, completing the proof.
\end{proof}

\section{Proof of Theorem \ref{mainresult}}\label{sec:reduce}
We first reduce the problem to preserving a linkage between two fixed sets.

\begin{proposition}\label{prop:exit}
Let $D$ be $k$-connected, $p=k+m-1$, $q=2p+2m-3$ and $d=\delta(D)>2q+p+m$. Suppose that $D$ contains no removable dipath of order $m$. Then there exist a digraph $K$, sets $L,S\subseteq V(K)$ and a nonempty set $Y\subseteq V(K)\setminus S$ such that $|L|=|S|=\lambda_K(L,S)=p$ and $\delta^+(K[Y])\geq d-(2q+p+m-2)$. Every dipath $P$ of order $m$ in $K[Y]$ satisfies $\lambda_{K-V(P)}(L,S)<p$.
\end{proposition}

\begin{proof}
A {\it separation} of $D$ is a partition $(A,T,B)$ of $V(D)$ with $A,B\neq\emptyset$, $|T|\leq p$ and no arc from $A$ to $B$. Such a separation exists, since otherwise any dipath of order $m$, obtained by greedy extension, is removable.

\smallskip
\noindent{\it A sufficient condition for removability.}
Let $\mathcal F$ consist of the nonempty sets $F\subseteq V(D)$ with $|N_D^\sigma(F)|\leq p$ and $F\cup N_D^\sigma(F)\neq V(D)$ for some $\sigma\in\{+,-\}$. Both sides of a separation belong to $\mathcal F$. Choose pairwise disjoint inclusion-minimal members $F_1,\cdots,F_t$ of $\mathcal F$, maximizing $t$ and then minimizing $\sum_i|F_i|$. We have $t\geq2$, since the two sides of a separation contain disjoint minimal members of $\mathcal F$. Fix a corresponding sign $\sigma_i$ for each $F_i$ and let $S_i=N_D^{\sigma_i}(F_i)$. We have
\begin{equation}\label{red:expansion}
 |F_i|\geq d+1-p,\quad |S_i|=p,\quad
 \min\{|N_D^+(X)|,|N_D^-(X)|\}>p\quad(\emptyset\neq X\subsetneq F_i).
\end{equation}
Indeed, the degree bound gives at least $d+1-p>2p$ vertices on each side of the separation with sides $F_i$ and $V(D)\setminus(F_i\cup S_i)$. Thus a proper nonempty subset violating the last inequality would belong to $\mathcal F$. Removing one vertex from $F_i$ increases the chosen neighborhood size by at most one, giving $|S_i|=p$.

If $\sigma_i=+$ and $\sigma_j=-$, there is no arc from $F_i$ to $F_j$. Otherwise $b=|F_i\cap S_j|$ and $c=|S_i\cap F_j|$ are positive. Since $F_i\setminus S_j$ sends no arc to $F_j$, \eqref{red:expansion} gives $p<|N_D^+(F_i\setminus S_j)|\leq b+p-c$. Hence $b>c$, whereas reversing all arcs and interchanging $i,j$ gives $c>b$.

Give each $F_i$ a new representative $h_i$. For any separation $(A,T,B)$, place $h_i$ on the left if $\sigma_i=+$ and $F_i$ meets $A$, or if $\sigma_i=-$ and $F_i$ misses $B$. Place all other representatives on the right.

\begin{claim}\label{red:both}
Each side contains a representative.
\end{claim}
\begin{proof}
Choose an inclusion-minimal nonempty $A_0\subseteq A$ with $|T_0|\leq p$, where $T_0=N_D^+(A_0)$. Let $B_0=V(D)\setminus(A_0\cup T_0)\supseteq B$. Since $A_0\in\mathcal F$ and $A_0$ contains a minimal member of $\mathcal F$, some $F_i$ meets $A_0$ by the maximality of $t$.

Suppose, to the contrary, that no representative lies on the left. Every $F_i$ meeting $A_0$ has sign $-$ and meets $B$. For each such $i$, as no arc goes from $A_0$ to $B_0$, $p<|N_D^-(F_i\cap B_0)|\leq |T_0\cap F_i|+p-|S_i\cap A_0|$. Hence $A_1=A_0\setminus(F_i\cup S_i)$ has $N_D^+(A_1)\subseteq(T_0\setminus F_i)\cup(A_0\cap S_i)$ of size less than $|T_0|$. Minimality gives $A_1=\emptyset$, so $|A_0\setminus F_i|\leq |A_0\cap S_i|<|T_0\cap F_i|\leq p$. Thus $|F_i|>|A_0|$ and $F_i$ contains more than half of $A_0$, since $|A_0|\geq d+1-p>2p$. Only one $F_i$ meets $A_0$, and replacing it by a minimal member inside $A_0$ decreases the sum of sizes, a contradiction. Reversing all arcs and signs and interchanging $A,B$ proves the other case.
\end{proof}

Split each $x\in V(D)$ into $x^-,x^+$ and replace $xy\in A(D)$ by $x^+y^-$ of capacity $k+1$. Add unit arcs $x^-x^+$ for $x\notin\bigcup_i F_i$ and $x^-h_i,h_ix^+$ for $x\in F_i$. Every cut separating representatives has capacity at least $k$. Otherwise let $Z$ consist of the vertices labeling crossing unit arcs of a cut of capacity less than $k$. Place each vertex of $D-Z$ in $F_i$ with $h_i$ and the others with $x^-$. Both sides are nonempty since $|F_i|>k$. A vertex on the left has $x^+$ on the left and one on the right has $x^-$ on the right. No arc of capacity $k+1$ crosses, so $D-Z$ is not strongly connected, a contradiction.

Delete arcs incident with representatives as long as the cut requirement holds. By integrality and minimality, every remaining such arc crosses a cut of capacity $k$ separating representatives. For $\sigma_i=+$ let $W_i$ consist of the vertices $x\in F_i$ with $x^-h_i$ left, and for $\sigma_i=-$ take those with $h_ix^+$ left. By Lemma \ref{red:cuts}, some $W_i$ has size at most $k$.

\begin{claim}\label{red:local}
Let $Q_i\subseteq F_i\setminus W_i$, $Q=\bigcup_i Q_i$ and $|Q|\leq m$. If $|N_D^{\sigma_i}(X)\setminus Q_i|\geq p$ for each $i$ and each $\emptyset\neq X\subseteq F_i\setminus Q_i$, then $D-Q$ is $k$-connected.
\end{claim}
\begin{proof}
Otherwise take a separation $(A,Q\cup Z,B)$ with $Z\cap Q=\emptyset$ and $|Z|<k$. Place the representatives as in Claim \ref{red:both}. Let $I_+$ consist of the indices of sign $+$ with $h_i$ on the left, and $I_-$ of those of sign $-$ with $h_i$ on the right. Put $U_\pm=\bigcup_{i\in I_\pm} F_i$. Put both copies of each vertex of $U_+$ on the left and of $U_-$ on the right. For the remaining vertices put both copies on the left for $A$, both on the right for $B$, and $x^-$ on the left and $x^+$ on the right for $Q\cup Z$. For $x\in F_i$ outside these unions, at most one of $x^-h_i,h_ix^+$ crosses, regardless of the side containing $h_i$. Thus at most $|Z\setminus(U_+\cup U_-)|$ unit arcs cross, since for $x\in Q_i$ outside the two unions the only possible crossing arc is $x^-h_i$ for sign $+$ or $h_ix^+$ for sign $-$, and this arc has been deleted. Also each vertex of $F_i\setminus(Q\cup Z)$ outside the two unions lies with its representative.

There are no arcs from $U_+$ to $U_-$ or from $A$ to $B$. For vertices outside $U_+\cup U_-$ move $y^-$ to the left if $y\in S_i\cap B$ for some $i\in I_+$, and $x^+$ to the right if $x\in S_i\cap A$ for some $i\in I_-$. These moves eliminate every crossing of capacity $k+1$, create no new one and cost at most one unit per copy. For $i\in I_+$, taking $X=F_i\cap A\neq\emptyset$ gives $p\leq |N_D^+(X)\setminus Q_i|\leq |Z\cap F_i|+p-|S_i\cap B|$. Similarly $|S_i\cap A|\leq |Z\cap F_i|$ for $i\in I_-$. Disjointness of the $F_i$ bounds the final cut capacity by $|Z|<k$, which is a contradiction.
\end{proof}

\smallskip
\noindent{\it Restricting the entrances to a block.}
Choose $i$ with $|W_i|\leq k$ and reverse $D$ if necessary so that $\sigma_i=+$. In this reversal we change every sign and keep the sets $W_i$. Both the hypothesis and the conclusion of Claim \ref{red:local} are invariant under this change. Put $F=F_i$, $S=S_i$ and $W_0=W_i$. Let $J$ have vertex set $F\cup S$ and all arcs of $D$ with tail in $F$. Write $f_G(X)=|N_G^+(X)|$ for any digraph $G$. By \eqref{red:expansion}, $|S|=p$, $d_J^+(v)\geq d$ for $v\in F$ and
\begin{equation}\label{red:exit}
 f_J(F)=p,\qquad f_J(X)\geq p+1\quad(\emptyset\neq X\subsetneq F).
\end{equation}
By Claim \ref{red:local}, for $R\subseteq F\setminus W_0$ with $|R|\leq m$, it suffices to have $f_{J-R}(X)\geq p$ for all $\emptyset\neq X\subseteq F\setminus R$ to ensure that $D-R$ is $k$-connected.

If $m=1$, choose $x\in F\setminus W_0$, which is possible since $|F|>k$. By \eqref{red:exit}, every nonempty $X\subseteq F\setminus\{x\}$ has $f_{J-x}(X)\geq p$, a contradiction. Thus $m\geq2$.

Call an inclusion-minimal nonempty $A\subseteq F$ with $f_J(A)\leq q$ a {\it block}. Choose a maximal family of pairwise disjoint blocks $A_1,\cdots,A_s$ and let $D_i=N_J^+(A_i)$. As in \eqref{red:expansion},
\begin{equation}\label{red:blocks}
 |A_i|\geq d+1-q,\qquad |D_i|=q,\qquad f_J(X)>q\quad(\emptyset\neq X\subsetneq A_i).
\end{equation}
Every nonempty $X\subseteq F$ with $f_J(X)\leq q$ contains a block and hence meets some $A_i$.

Construct a network with representatives $h_i$ of the blocks, a sink $z$ and a copy $x^-$ of every vertex of $J$. For $x$ outside the blocks add $x^+$, a unit arc $x^-x^+$ and arcs $x^+y^-$ for $xy\in A(J)$, as well as $x^+z$ if $x\in S$. Both $x^+y^-$ and $x^+z$ have capacity $p+1$. For each $i$ add unit arcs $x^-h_i$ for $x\in A_i$ and $h_iu^-$ for $u\in D_i$.

Consider cuts with $z$ on the right and at least one representative on the left. Require that every such cut have capacity at least $p$. For a violating cut let $Z$ consist of the vertices labeling crossing unit arcs, using $u$ for $h_iu^-$ and $x$ otherwise. Then $|Z|<p$. Place surviving block vertices with their representatives and other surviving vertices with $x^-$. All surviving vertices of $S$ are on the right.

Suppose that an arc $xy$ of $J-Z$ goes from left to right. Its ends cannot belong to the same block, since the surviving vertices of a block are placed with its representative. If $x\in A_i$, then $y\in D_i$ and $h_i$ is on the left. The unit arc $h_iy^-$ cannot cross since $y\notin Z$. If $x$ is in no block, then $x^-$ and $x^+$ are on the left since $x\notin Z$, and the arc $x^+y^-$ of capacity $p+1$ cannot cross. In either case $y^-$ is on the left. If $y\in A_j$, the unit arc $y^-h_j$ cannot cross since $y\notin Z$, so $h_j$ is on the left. Thus $y$ lies on the left in all cases, a contradiction.

As $|A_i|>p$, the left side in $J-Z$ is a nonempty subset of $F$. Its boundary in $J$ lies in $Z$, contradicting \eqref{red:exit}.

Delete arcs $x^-h_i$ as long as the requirements hold. Let $M_i$ consist of the vertices $x\in A_i$ whose arcs $x^-h_i$ remain. By minimality, each remaining arc $x^-h_i$ crosses a cut of capacity $p$ with $z$ on the right and some representative on the left. By the fixed sink case of Lemma \ref{red:cuts}, $\sum_i|M_i|\leq p(s-1)$, also true for $s=1$ since $M_1=\emptyset$ then. As $\sum_i|W_0\cap A_i|\leq k\leq p$, there is an index $j$ with $|M_j|+|W_0\cap A_j|\leq p$. Put $A=A_j$, $M=M_j$ and $T=N_J^+(A)$. Delete all arcs from $F\setminus A$ to $A\setminus M$ in $J$ to obtain $G_0$.

\begin{claim}\label{red:meeting}
If $X\subseteq F$ meets some $A_i$, then $f_{G_0}(X)\geq p$.
\end{claim}
\begin{proof}
Let $Z=N_{G_0}^+(X)$ and $I=\{i\mid X\cap A_i\neq\emptyset\}$. Put $h_i$ and all copies in $A_i$ on the left for $i\in I$, and all other representatives and $z$ on the right. Of the remaining copies put $x^-$ on the left exactly for $x\in X\cup Z\cup(A\setminus M)$ and $x^+$ on the left exactly for $x\in X$. No arc of capacity $p+1$ crosses. The arcs $x^-x^+$ and $x^-h_i$ contribute at most $|Z\setminus\bigcup_{i\in I}A_i|$, since $A\setminus M$ has no retained arcs to $h_j$. For $i\in I$, $|D_i|\leq f_J(X\cap A_i)\leq |A_i\cap Z|+|D_i\cap(X\cup Z\cup(A\setminus M))|$. Indeed, all arcs deleted from $J$ lead to $A\setminus M$ and none is internal to a block. All vertices in the last term have negative copies on the left, so at most $|A_i\cap Z|$ crossing arcs leave $h_i$. The cut thus has capacity at most $|Z|$, proving the claim.
\end{proof}

If $R\subseteq A\setminus M$, $|R|\leq m$ and $\emptyset\neq X\subseteq F\setminus R$ satisfies $f_{J-R}(X)<p$, then $f_J(X)\leq p+m-1\leq q$, so $X$ meets some block. In fact $X$ meets $A$, since otherwise $f_{G_0}(X)\leq f_{J-R}(X)$, contrary to Claim \ref{red:meeting}.

Let $J_0$ be obtained from $J$ by deleting all arcs with tail in $A$. We have $\lambda_{J_0}(T,S)=p$. Otherwise some set $Z$ of fewer than $p$ vertices separates $T$ from $S$ in $J_0$. We may take $Z$ disjoint from $A$, since no dipath from $T$ to $S$ in $J_0$ meets $A$. The union of $A$ and the set reachable from $T\setminus Z$ in $J-A-Z$ is a nonempty subset of $F$ with boundary in $J$ contained in $Z$, contrary to \eqref{red:exit}. Fix a $(T,S)$-linkage of order $p$ in $J_0$ and let $U_0$ consist of the vertices of $T$ which are not initial vertices of its dipaths. Then $|U_0|=q-p$.

\begin{claim}\label{red:additional}
There exists $M'\subseteq A$ with $|M'|\leq q-p$ such that for each $U\subseteq U_0$ there are at least $\min\{|U|,p+1\}$ vertex disjoint dipaths from $U$ to $S\cup M'$ in $J_0$.
\end{claim}
\begin{proof}
Put $B=S\cup A$ and write $\lambda=\lambda_{J_0}$. Let $B_0$ be the set of terminal vertices of a maximum $(U_0,B)$-linkage and take $M'=B_0\cap A$. Thus $|M'|\leq |U_0|=q-p$. For $U\subseteq U_0$, take minimum cuts for $(U,B_0)$ and $(U_0,B)$ in the split network with unit splitting arcs and all original arcs of capacity $|J|+1$, requiring negative copies of starts on the left and positive copies of terminals on the right. The intersection and union of their left sides are allowed for $(U,B)$ and $(U_0,B_0)$, respectively. Submodularity gives $\lambda(U,B_0)+\lambda(U_0,B)\geq\lambda(U,B)+\lambda(U_0,B_0)$. Since $\lambda(U_0,B_0)=\lambda(U_0,B)$, we have $\lambda(U,B_0)=\lambda(U,B)$. If $\lambda(U,B)<\min\{|U|,p+1\}$, then after deleting a minimum separating set, the vertices reachable from the surviving starts form a nonempty subset of $F\setminus A$ with boundary in $J$ of size at most $p$, contrary to \eqref{red:exit}.
\end{proof}

\smallskip
\noindent{\it Choosing the terminal sets.}
Put $W=(W_0\cap A)\cup M\cup M'$ and $\Omega=A\setminus W$. We have $|W|\leq p+(q-p)=q<|A|$ by \eqref{red:blocks}. Let $G$ be obtained from $J$ by deleting all arcs from $F\setminus A$ to $\Omega$. In $G$ every vertex of $A$ retains all its outgoing arcs, and no arc from outside $A$ enters $\Omega$. For $R\subseteq\Omega$ with $|R|\leq m$, let $G_R=G-R$. The fixed $(T,S)$-linkage and the dipaths in Claim \ref{red:additional} survive in $G_R$, since each dipath meeting $A$ ends in $M'$. Call $R$ {\it admissible} if
\begin{equation}\label{red:admissible}
 f_{G_R}(X)\geq p\qquad(X\subseteq F\setminus R,\ X\cap A\neq\emptyset).
\end{equation}
Since $G_0\subseteq G$, Claim \ref{red:meeting} gives admissibility of $\emptyset$. For admissible $R$ of size at most $m$, the observation following Claim \ref{red:meeting} gives $f_{J-R}(X)\geq p$ for every nonempty $X\subseteq F\setminus R$. Thus $D-R$ is $k$-connected by Claim \ref{red:local}.

Every subset $R'$ of an admissible $R$ is admissible. Indeed, for $X\subseteq F\setminus R'$ meeting $A$, if $X\setminus R$ meets $A$, then $N_{G_R}^+(X\setminus R)\subseteq N_{G_{R'}}^+(X)$. Otherwise $X\cap A\subseteq R$ and a vertex there has at least $d-q-m>p$ out-neighbors in $A\setminus R$, all outside $X$.

For a digraph $D'$ put $\Gamma_{D'}(X)=X\cup N^+_{D'}(X)$. Suppose that $X\subseteq F\setminus R$ and $\emptyset\neq X\cap A\subsetneq A$. Write $a=|N^+_{G_R}(X)\cap A|$. By \eqref{red:blocks}, $q+1\leq f_J(X\cap A)\leq |R|+a+|\Gamma_{G_R}(X)\cap T|$. On each dipath of the fixed linkage starting in $\Gamma_{G_R}(X)$, the first vertex outside $X$ belongs to $N^+_{G_R}(X)\setminus A$. These vertices are distinct, so $|\Gamma_{G_R}(X)\cap(T\setminus U_0)|\leq f_{G_R}(X)-a$. Consequently,
\begin{equation}\label{red:tight}
 |U_0\setminus\Gamma_{G_R}(X)|\leq |R|+f_{G_R}(X)-p-1.
\end{equation}

For admissible $R$ with $|R|\leq m-1$, call a set attaining equality in \eqref{red:admissible} {\it tight}. In particular $F\setminus R$ is tight since it meets $A$ and its boundary lies in $S$. For two tight sets $X_1,X_2$, put $V=X_1\cap X_2$ and $Z=(\Gamma_{G_R}(X_1)\cap\Gamma_{G_R}(X_2))\setminus V$. Since the closed out-neighborhood of the union is the union of the closed out-neighborhoods, $N_{G_R}^+(V)\subseteq Z$ and $|Z|=2p-f_{G_R}(X_1\cup X_2)\leq p$.

Suppose that $V$ misses $A$. Each $X_i\cap A$ is a nonempty proper subset of $A$. By \eqref{red:tight}, $U=U_0\cap(V\cup Z)$ has size at least $q-p-2(m-2)=p+1$. By Claim \ref{red:additional}, there are $p+1$ vertex disjoint dipaths from $U$ to $S\cup M'$ in $G_R$. Each starts in $Z$ or leaves $V$ through $Z$, since $V\subseteq F\setminus A$. This contradicts $|Z|\leq p$. Thus $V$ meets $A$, and $p\leq f_{G_R}(V)\leq |Z|\leq p$ proves that $V$ is tight.

Let $H(R)$ be the intersection of all tight sets. It is tight, and
\begin{equation}\label{red:one-more}
 x\in H(R)\cap\Omega\quad\Longrightarrow\quad R\cup\{x\}\text{ is admissible},
\end{equation}
since any violation after deleting $x$ would previously have been a tight set missing $x$. A vertex of $H(\emptyset)\cap A$ has at least $d-q-p-|W|>0$ out-neighbors in $H(\emptyset)\cap\Omega$.

We maintain an ordered list $R$ of distinct vertices of $\Omega$ and a set $E$, identifying $R$ with its vertex set in set operations. Initially $R=\emptyset$ and $E=H(\emptyset)\setminus W$. Write $C=E\cap\Omega$. At the beginning of each round $R$ is admissible and
\begin{equation}\label{red:invariant}
 |R|\leq m-1,\quad E\subseteq F\setminus(W\cup R),\quad
 f_{G_R}(E)\leq p+|W|,\quad \emptyset\neq C\subseteq H(R).
\end{equation}
These conditions hold initially since removing $W$ increases the boundary of $H(\emptyset)$ by at most $|W|$. As $E$ misses $W$, each out-neighbor of a vertex of $C$ outside $C$ lies in $T$, $R$ or $N_{G_R}^+(E)$. Hence
\begin{equation}\label{red:candidate-degree}
 \delta^+(G[C])\geq d-q-|R|-p-|W|.
\end{equation}

For $y\in C$ let $\beta(y)$ be the largest order of a dipath $P$ in $G[C]$ ending at $y$ with $|R\cup V(P)|\leq m$ and $R\cup V(P)$ admissible. By \eqref{red:one-more}, $\beta(y)\geq1$. Also $\beta(y)<m$, since otherwise $V(P)$ is admissible and $P$ removable. Choose $x$ minimizing $\beta(x)$, append it to $R$ and record $\beta_x=\beta(x)$. The new list $R^+$ is admissible by \eqref{red:one-more} and has at most $m-1$ entries, as verified below. Put $H=H(R^+)$, $E^+=(E\setminus\{x\})\cap H$ and $C^+=E^+\cap\Omega$. If $C^+=\emptyset$, stop. Otherwise, as long as the list is nonempty and its last entry receives no arc from $C^+$ in $G$, remove that entry and restore the vertex. Let $R'$ be the resulting list. Continue with $R'$ and $E^+$.

\begin{claim}\label{red:records}
The procedure preserves \eqref{red:invariant} and admissibility, and terminates.
\end{claim}
\begin{proof}
The recorded values strictly decrease along the list. Indeed, if $u$ is the last entry of $R$, the preceding round gives $yu\in A(G)$ for some $y\in C$. Take a dipath $P$ realizing $\beta(y)$. As the sets $C$ only shrink, all vertices of $P$ were candidates when $u$ was chosen. The list then, just before appending $u$, was $R\setminus\{u\}$, since entries can only be removed from the end. As $(R\setminus\{u\})\cup V(Pu)=R\cup V(P)$ is admissible and $|Pu|\leq m$, the dipath $Pu$ was considered when $\beta_u$ was determined. Hence $\beta_x\leq\beta(y)\leq\beta_u-1$. Removing entries preserves strict decrease. Thus even $R^+$ has at most $m-1$ entries.

Suppose the procedure continues. Since $H$ is tight and $(E\setminus\{x\})\cup H$ meets $A$, submodularity in $G_{R^+}$ gives $f_{G_{R^+}}(E^+)\leq f_{G_{R^+}}(E\setminus\{x\})\leq f_{G_R}(E)\leq p+|W|$. Restoring vertices leaves this boundary unchanged. They receive no arc from $C^+$, and $E^+\setminus C^+$ lies outside $A$, with no arcs into $\Omega$. The subset $R'$ of $R^+$ is admissible. If $R'$ is nonempty it is exactly the list just after its last surviving entry was appended. At that step the candidates were restricted to $H(R')$, so $C^+\subseteq H(R')$. For $R'=\emptyset$ the same follows from initialization. Hence the assertion follows by induction. The process terminates since each round removes $x$ from $C$ permanently.
\end{proof}

By Claim \ref{red:records}, the process stops. Let $R_*=R^+$, $H=H(R_*)$, $L=N_{G_{R_*}}^+(H)$, $K=G-H$ and $Y=C$. Tightness gives $|L|=p$. Since $C^+=\emptyset$ and $x\notin H$, we have $Y\subseteq V(K)\setminus S$. Just before $x$ was appended, $|R|=|R_*|-1\leq m-2$. Hence \eqref{red:candidate-degree} and $|W|\leq q$ give $\delta^+(K[Y])\geq d-(2q+p+m-2)$.

We have $\lambda_K(L,S)=p$. Otherwise let $Z$ be a set of fewer than $p$ vertices meeting every dipath from $L$ to $S$ in $K$. If some vertex of $S$ were reachable from $H$ in $G_{R_*}-Z$, the part after the last departure from $H$ would be a dipath in $K-Z$ starting in $L$ and ending in $S$. This includes the case of a single vertex in $L\cap S$. Thus the reachable set is contained in $F\setminus R_*$, meets $A$ and has boundary in $G_{R_*}$ contained in $Z$, contrary to admissibility.

Suppose now that $P$ is a dipath of order $m$ in $K[Y]$. Put $B=V(P)$ and suppose that $\lambda_{K-B}(L\setminus B,S)=p$. Since all $p$ vertices of $L$ must serve as initial vertices, $B$ misses $L$. We show that $B$ is admissible. Suppose, to the contrary, that some $X\subseteq F\setminus B$ meeting $A$ has $f_{G_B}(X)<p$. Put $V=X\cap H$ and $Z=(\Gamma_{G_B}(X)\cap\Gamma_{G_{R_*}}(H))\setminus V$. As $B$ misses $H\cup L$, every arc of $G_{R_*}$ leaving $V$ survives in $G_B$. Thus $N^+_{G_{R_*}}(V)\subseteq Z$. If $V$ meets $A$, then $|Z|\geq p$ by admissibility of $R_*$.

If $V$ misses $A$, then $X\cap A$ and $H\cap A$ are both nonempty proper subsets of $A$. Apply \eqref{red:tight} with $B,X$ and $R_*,H$, respectively. Since $f_{G_B}(X)\leq p-1$ and $|R_*|\leq m-1$, $U=U_0\cap(V\cup Z)$ has size at least $q-p-2(m-2)=p+1$. As before, each of the $p+1$ vertex disjoint dipaths from $U$ to $S\cup M'$ in $G_{R_*}$ given by Claim \ref{red:additional} meets $Z$. In either case $|Z|\geq p$.

Every vertex of $Z\cap H$ belongs to $N^+_{G_B}(X)$, and $Z\setminus H\subseteq L$. Take an $(L,S)$-linkage of order $p$ in $K-B$. For $u\in Z\setminus H$ let $y_u$ be the first vertex outside $X$ on the linkage dipath starting at $u$. It exists since $X\cap S=\emptyset$. If $y_u=u$, then $u\in\Gamma_{G_B}(X)\setminus X$. Otherwise its predecessor lies in $X$. Hence $y_u\in N^+_{G_B}(X)$, since $K-B$ is a subdigraph of $G_B$. These vertices are distinct and lie outside $H$. Together with $Z\cap H$ they give at least $p$ external out-neighbors of $X$ in $G_B$, a contradiction. Thus $B$ is admissible and $P$, read backwards if $D$ was reversed, is removable, contrary to our assumption.
\end{proof}

\begin{proof}[Proof of Theorem \ref{mainresult}]
Suppose, to the contrary, that $D$ has no removable dipath of order $m$. Put $p=k+m-1$ and $q=2p+2m-3$. Since $d=\delta(D)\geq15k+33m-32=15p+18m-17$, we have $d>2q+p+m$. Take $K,L,S$ and $Y$ as in Proposition \ref{prop:exit}. Since $\delta^+(K[Y])\geq d-(5p+5m-8)\geq10p+13m-9$, Theorem \ref{linkage} gives a dipath $P$ of order $m$ in $K[Y]$ with $\lambda_{K-V(P)}(L,S)=p$, a contradiction.
\end{proof}

\section{Proof of Theorem \ref{linkage}}\label{sec:linkproof}

\subsection{Reducing the order of the digraph}
\begin{lemma}\label{lem:compression}
Suppose that Theorem \ref{linkage} does not hold for $p,m$. Let $D_*=7p+12m-7$. Then there exist a nonempty digraph $\widehat G$ and two subsets $\widehat A,\widehat B$ of $V(\widehat G)$ with $|\widehat A|=|\widehat B|=\lambda_{\widehat G}(\widehat A,\widehat B)=t$, $1\leq t\leq p$, such that
\begin{equation}\label{eq:order}
       \delta^+(\widehat G)\geq D_*,\qquad
       |\widehat G|\leq (D_*+1)t(m-1)\leq28p^3,
\end{equation}
and $\lambda_{\widehat G-V(P)}(\widehat A,\widehat B)<t$ for every dipath $P$ of order $m$ in $\widehat G$.
\end{lemma}
\begin{proof}
Take a counterexample and apply Lemma \ref{lem:local} with $q=p$ and $c=2$. Let $G$ now denote the digraph induced by $Y'$. Then $\delta^+(G)\geq 10p+13m-9-3p=D_*+m-2$. Let $\mathcal P$ consist of the nonempty subdipaths in $Y'$ of the first linkage. Put $t=|\mathcal P|$, let $A,B$ now denote the initial and terminal sets of these subdipaths and put $Z=\bigcup_{P\in\mathcal P}V(P)$. By Lemma \ref{lem:splice} with no additional forbidden vertices, no dipath of order $m$ in $G$ can be deleted while keeping a full $(A,B)$-linkage. In particular, $G-Z$ has no dipath of order $m$. Thus $t\geq1$, since otherwise we could take such a dipath greedily in $G$. Each member of $\mathcal P$ has order less than $m$, since any $m$ consecutive vertices on it avoid the entire second linkage by Lemma \ref{lem:local}(ii). Hence $m\geq2$, $A\cup B\subseteq Z$ and $|Z|\leq t(m-1)$.

Order $Z$ first. As long as some vertices remain, take as the next vertex the last vertex $x$ of a longest dipath in the digraph induced by the remaining vertices. Every out-neighbor of $x$ still remaining lies on this dipath. Thus $x$ has at most $m-2$ such out-neighbors and at least $D_*+m-2-(m-2)=D_*$ earlier out-neighbors.

The vertices of $\widehat G$ will be pairwise vertex disjoint dipaths of $G$, called {\it segments}. For each $z\in Z$ take the singleton $z$ as a fixed segment. Choose $D_*$ distinct out-neighbors of each $z\in Z$, including its successor on its member of $\mathcal P$ if it has one. Start one new segment at each distinct chosen vertex outside $Z$, even if several vertices of $Z$ chose it. For each choice $zy$, put an arc from the segment of $z$ to the segment of $y$, and record $zy$ with this arc. No further segments will be started. We shall only extend a segment at its terminal vertex, and a fixed segment will never be extended.

Consider the vertices outside $Z$ in reverse order. Just before processing $x$, we maintain the following two properties.
\begin{enumerate}[label=(\roman*),itemsep=0pt,topsep=2pt]
\item All vertices of each fixed segment outside $Z$ have been processed.
\item Each segment not yet fixed has precisely one unprocessed vertex, namely its terminal vertex.
\end{enumerate}
Both properties hold initially. If $x$ belongs to no segment, pass to the next vertex. Otherwise $x$ is the terminal vertex of a segment $Q$ not yet fixed. If an earlier out-neighbor $y$ of $x$ belongs to no segment, replace $Q$ by $Qy$. Since $y$ is still unprocessed, (i) and (ii) are preserved.

If no such $y$ exists, fix $Q$ and choose $D_*$ distinct earlier out-neighbors of $x$. Each of them is either a singleton in $Z$ or an unprocessed vertex of a segment other than $Q$. By (ii) no two of them belong to the same segment. For each chosen $y$ put an arc from $Q$ to the segment containing $y$ and record $xy$ with this arc. After processing $x$ both properties again hold.

At the end all segments are fixed by (ii). They are never merged. Thus the $D_*$ distinct heads chosen for any one segment, including a singleton in $Z$, still belong to distinct segments, all different from the tail segment. This gives $\delta^+(\widehat G)=D_*$. Since at most $D_*|Z|$ segments were started outside $Z$, we obtain \eqref{eq:order} by $t\leq p$ and $D_*\leq27p$. The singletons of $A$ and $B$ form $\widehat A$ and $\widehat B$, respectively. All arcs of $\mathcal P$ were retained between singletons, so $\lambda_{\widehat G}(\widehat A,\widehat B)=t$.

We show how to recover a family of vertex disjoint dipaths simultaneously. For every arc $QQ'$ of $\widehat G$ the recorded arc leaves the terminal vertex of $Q$, since $Q$ was already fixed when we chose the arc. Its head may now be an internal vertex of $Q'$, since $Q'$ may have been extended later.

Let $Q_1Q_2\cdots Q_j$ be one of the dipaths in $\widehat G$. Let $x_i$ be the terminal vertex of $Q_i$ in $G$, let $y_1$ be the initial vertex of $Q_1$, and for $2\leq i\leq j$ let $x_{i-1}y_i$ be the recorded arc for $Q_{i-1}Q_i$. Then $Q_1[y_1,x_1]Q_2[y_2,x_2]\cdots Q_j[y_j,x_j]$ is a dipath of order at least $j$ in $G$. Indeed, each displayed subdipath is a nonempty suffix and consecutive suffixes are joined by the recorded arcs. No vertex is repeated, since the segments are disjoint. Distinct dipaths of the family use disjoint sets of segments, so their recovered dipaths are vertex disjoint. Any end in $\widehat A\cup\widehat B$ is a singleton and its original vertex is preserved.

If $\widehat G$ has a dipath $\widehat P$ of order $m$ whose deletion leaves an $(\widehat A,\widehat B)$-linkage of order at least $t$, apply this construction to $\widehat P$ and $t$ linkage dipaths together. Keep any $m$ consecutive vertices of the dipath obtained from $\widehat P$. The resulting dipath $P$ is disjoint from all $t$ recovered dipaths from $A$ to $B$, contrary to the choice of $G,A,B$.
\end{proof}

\subsection{The recursive problem}
We shall apply the following theorem to the digraph in Lemma \ref{lem:compression} with $L=p$. In the proof below $p$ will denote a local parameter.
\begin{theorem}\label{finite}
Let $L$ be a positive integer and let $m_0\leq L$ and $t_0\leq L$ be positive integers. Suppose that a nonempty digraph $G$ of order at most $28L^3$ has a full $(A,B)$-linkage of order $t_0$ and $\delta^+(G)\geq D_*=7L+12m_0-7$. Then some dipath $P$ of order $m_0$ satisfies $\lambda_{G-V(P)}(A,B)=t_0$.
\end{theorem}

\begin{proof}
We allow the parameters $t,m,d$ to change, starting at $t_0,m_0,D_*$. An instance consists of a nonempty digraph $G$ of order at most $28L^3$ with $|A|=|B|=\lambda_G(A,B)=t$, and a possibly empty external dipath $T_0$ disjoint from $G$, of order less than $m$, together with arcs from $G$ to $T_0$. Every vertex of $G$ has at least $d$ out-neighbors in $G$ or on $T_0$. The solution sought is a dipath $P$ of order $m$ starting in $G$ and formed from a dipath in $G$ possibly followed by a suffix of $T_0$, such that $G-(V(P)\cap V(G))$ has a full $(A,B)$-linkage. From a longer such dipath one can take the last $m$ vertices, since $|T_0|<m$.

The budget argument below will guarantee
\begin{equation}\label{deg}
       (43/8)t+5m\leq d\leq D_*.
\end{equation}
If $t=0$ then $\delta^+(G)\geq d-m+1$ suffices by greedy extension. We allow $m=1$ in the reduction. Every common terminal of a full linkage forms a singleton dipath. Set these aside and delete their vertices, renaming the remaining terminals $A,B$ and their number on either side $p$. This leaves a nonempty induced subdigraph $\Gamma$, with each vertex having at least $d-t+p$ out-neighbors in $\Gamma$ or on $T_0$. If $p=0$, find a dipath of order $m$ greedily in $\Gamma$ and restore the singletons. Otherwise retain \emph{all} $p$ targets. To choose the number of targets to be treated, put $c_1=43/8$, $c_2=31/4$ and $\rho=(m_0-1)/L$. For $s\geq0$ let
\begin{equation}\label{pot:definition}
 \Phi(s)=c_1s+c_2L\rho^{5/8}(s/L)^{1/8}.
\end{equation}
At each reduction with $t>0$, put $\eta=2/\Phi'(t)$ and $R=\ceil{\eta t}$. In particular, $0<\eta\leq2/c_1<1$ and $1\leq R\leq t$.
\subsection{A minimal nonempty tight set and the auxiliary arcs}
For each $z\in B$ keep a dipath $S_z$ ending at $z$ with initial vertex $e_z$, initially the singleton $z$. Call these dipaths suffixes. After release, $S_z$ is permanently reduced to the singleton $z$. Write $a$ for the number of releases, initially zero, $E=\{e_z:z\in B\}$, and $E_0$ for the set of heads $e_z$ of unreleased suffixes. Maintain $U,O$ and a dipath $T$ of order less than $m$, initially $U=A$, $O=V(\Gamma)\setminus(A\cup B)$ and $T=T_0$. The sets $U,O$, all suffixes and $V(T)\cap V(\Gamma)$ partition $\Gamma$. Any external part of $T$ is a suffix of both $T_0$ and $T$. We also have $A\subseteq U$.

The auxiliary digraph $J$ has vertex set $U\cup O\cup E$. Its arcs are exactly the following.
\begin{enumerate}[label=(\roman*),itemsep=0pt]
\item The arcs of $\Gamma$ from $U$ to $(U\setminus A)\cup O$.
\item The arcs of $\Gamma$ from $O$ to $O\cup E_0$.
\item An arc $ue_z$ for $u\in U$ whenever $u$ has an out-neighbor $y$ on $S_z$ in $\Gamma$. Record one such $y$ with this arc.
\end{enumerate}
We maintain a full $(A,E)$-linkage in $J$. Initially use the given linkage since no terminal can be internal on one of its dipaths. To complete a linkage, replace its last arcs of type (iii) by $uy$ followed by $S_z[y,z]$, and extend each last arc $ve_z$ of type (ii) by all of $S_z$ after $e_z$. This gives a full $(A,B)$-linkage in $\Gamma$ avoiding $T$. Indeed the suffixes are disjoint and no suffix vertex occurs internally in $J$. In particular the last arc out of $O$ always enters the \emph{first} vertex of its suffix, whereas an arc out of $U$ may enter the interior.

Let $f(X)=|A\setminus X|+|N_J^+(X)|$. Since no arc enters $A$, Menger's theorem gives $\lambda_J(A,C)=\min_{X\subseteq V(J)\setminus C} f(X)$. Indeed the two sets counted by $f(X)$ are disjoint and together separate $A$ from $C$. Conversely take $X$ reachable from the surviving sources after deleting a separator. For $C=E$ the minimum is $p$. Call the minimizing sets tight. Both $\emptyset$ and $V(J)\setminus E$ are tight. Take an inclusion-minimal \emph{nonempty} tight set $H$. For any tight set $X$ missing at least one vertex of $H$ we have
\begin{equation}\label{disjoint}
    (X\cup N_J^+(X))\cap(H\cup N_J^+(H))=\emptyset .
\end{equation}
In fact $f$ is submodular, since it is the cardinality of the closed out-neighborhood plus a modular function. Thus $X\cap H$ is tight and hence empty by minimality. Equality in submodularity now implies \eqref{disjoint} since the closed out-neighborhood of the empty set is empty.

It follows that
\begin{enumerate}[label=(\alph*),itemsep=0pt]
\item for each $v\in H\setminus A$, $J-v$ admits a full $(A,E)$-linkage,
\item for each $v\in H$ and $e\in N_J^+(H)\cap E$, $J$ admits a full $(A,(E\setminus\{e\})\cup\{v\})$-linkage.
\end{enumerate}
In (a), failure would give a tight set $X$ missing $v$ with $v\in N_J^+(X)$, contrary to \eqref{disjoint}. In (b), failure gives a set $X$ disjoint from the new target set with $f(X)<p$. Necessarily $e\in X$. Since $e$ is a sink outside $A$, $X\setminus\{e\}$ is tight with $e$ in its out-neighborhood. This contradicts \eqref{disjoint} for $X\setminus\{e\}$. This also covers $v\in A$ using the singleton at $v$.

For each $z$, record $e_z$ up to the moment just before its release, keeping this last value after release. Let $K$ consist of the recorded vertices. Let $N^+(v)$ denote the set of out-neighbors in $\Gamma$ or on $T_0$. We maintain
\begin{equation}\label{ordinary}
      N^+(v)\subseteq O\cup A\cup K\cup V(T)\qquad (v\in O).
\end{equation}
This holds initially. Until $a\geq R$ or no operation applies, perform the first applicable operation, then recompute $J,H$. When a set $D$ leaves $O$, record the values $O_D,T_D,K_D$ just before that operation.

{\it Operation 1.} Suppose $v\in H\cap U$ sends an arc in $\Gamma$ to $y\in S_z$ for an unreleased suffix. By (iii), $e_z\in N_J^+(H)$. Use (b) to obtain the linkage to $(E\setminus\{e_z\})\cup\{v\}$. The dipath to $v$ lies entirely in $U$, since $O$ cannot reach $U$ in $J$. No dipath of this linkage visits any vertex of $S_z$, since $e_z$ is an unused sink. Release $S_z$, move its vertices other than $z$ into $U$ and increase $a$ by one. Extend the dipath to $v$ by $vy$ and the suffix from $y$ to $z$. This is valid in the new $J$, with the final arc represented by (iii) for the singleton $z$. All other used arcs are still available. The set $K$ is unchanged, so \eqref{ordinary} persists.

{\it Operation 2.} Suppose $\emptyset\ne O\cap H\ne O$. Set $D=O\setminus H$. Choose a full linkage to $E$ and save its completed linkage together with $D$. The separator $Z=(A\setminus H)\cup N_J^+(H)$ has size $p$. Each dipath of the linkage in $J$ meets $Z$ exactly once, and all of $Z$ is used. By its first visit to $D$ a dipath has met $Z$, either at its source outside $H$ or at the first vertex after leaving $H$. It cannot return to $H$ since it would meet $Z$ again on leaving $H$ to reach $E$. Thus its intersection with $D$ is one segment, followed immediately by an arc of type (ii) entering some $e_z\in E_0$. In particular, this arc exists in $\Gamma$ and the completed linkage has the very same segments in $D$.

Prepend each such segment to its suffix. Move the unused vertices of $D$ into $U$ and replace $O$ by $O\cap H$. Truncate each affected dipath at its first vertex in $D$. Its last arc is valid by (ii) or (iii) with the new head, and all unaffected linkage dipaths are unchanged since their terminal suffixes did not change. Any arc in $\Gamma$ from the remaining $O$ into $D$ used to be an arc of type (ii) with its head in $Z$. Hence its head was used and was the first vertex of a segment, as a later vertex would be a second visit to $Z$. The former head of an extended suffix followed the unique visit to $Z$, so it is not in $Z$ and cannot receive an arc from the remaining $O$ by (ii). This proves \eqref{ordinary} after updating $K$.

{\it Operation 3.} Suppose $O\subseteq H$. If some arc from $O$ enters $T$, take the first such vertex $y$ along $T$ and choose $v\in O$ with $vy$ an arc. Replace $T$ by $v$ followed by the suffix from $y$. If no such arc exists take any $v\in O$ as the new singleton $T$. Remove $v$ from $O$ and return discarded internal vertices to $U$. The old $O$ sends no arc to the discarded part, proving \eqref{ordinary}. By (a) there is a full linkage in the old $J-v$. Its arcs persist, as $E$ and every suffix are unchanged. In particular its completion avoids the new $T$. If $|T|=m$, restore the singleton common terminals and finish.

Initially $O\ne\emptyset$ by the degree bound. When $O$ is nonempty and $|T|<m$, \eqref{ordinary} gives $|O|\geq d-t-p-(m-1)>1$. Hence $O$ never becomes empty. Each operation increases $a$ or decreases $|O|$, so the process stops.

\subsection{The first reduction and the last set removed}
\noindent{\it Step I.} If $a\geq R$, complete a full linkage. Each member meeting $O$ does so in one segment, since there is no arc in $J$ from $O$ to $U$. It then enters an unreleased suffix, so the order $t'$ of the linkage formed by these segments is at most $p-R\leq t-R$. By \eqref{ordinary} each vertex of $O$ has at least $d-t+p-2p\geq d-2t$ out-neighbors in $O$ or on $T$. Use the instance on $\Gamma[O]$, with the initial and terminal sets of these segments, external dipath $T$, where $t'\leq (1-\eta)t$, $m'=m$ and $d'=d-2t$. If $P'$ solves this instance, apply Lemma \ref{lem:splice} in $\Gamma$ to the completed linkage with $Y=O$, $Q=V(P')\cap O$ and $Z=V(T)\cap V(\Gamma)$. This restores all $p$ dipaths avoiding $P'$. Its part outside $\Gamma$ is a suffix of $T_0$ if present. Restoring the common singleton terminals gives the desired solution.

Suppose now that $a<R$ and no operation applies, so $H\subseteq U$. No vertex of $H$ sends an arc to any unreleased suffix. Moreover $H\setminus A\ne\emptyset$. Indeed, if $H\subseteq A$, each vertex in $H$ has all its out-neighbors in $A\cup N_J^+(H)\cup V(T)\cup V(T_0)$, a set of size at most $2p+2(m-1)<d-t+p$. Here an arc to a released singleton is represented in $J$ by (iii), and every remaining out-neighbor outside $A$ and the two dipaths is represented by (i).

Every vertex of $U\setminus A$ was once in $O$. Choose the last set $D$ removed from $O$ that meets the present $H$. Put $F=H\cap D=H\cap O_D$, $T_1=T_D$ and $T_2=T$. Indeed, $O_D$ consists of $D$, all later removals and the present $O$. Only $D$ meets the present $H$. Both $T_1$ and $T_2$ are disjoint from $F$. For $v\in F$ we have
\begin{equation}\label{F}
        |N^+(v)\cap(F\cup V(T_1)\cup V(T_2))|
               \geq d-t+p-3p\geq d-3t.
\end{equation}
Indeed, \eqref{ordinary} at the departure of $D$ confines the old out-neighbors to $O_D\cup A\cup K_D\cup V(T_1)$. Any out-neighbor in $O_D\setminus F$ outside $A\cup V(T_2)$ is now outside $H$ and cannot be on an unreleased suffix by Operation 1. Thus it belongs to $N_J^+(H)$ by (i) or (iii). This proves \eqref{F} since $|N_J^+(H)|\leq p$ and $|K_D|\leq p$.

By \eqref{deg} and \eqref{F}, $|F|>1$, so $D$ departed by Operation 2. Write $\mathcal L_1$ for the completed linkage saved then and $\mathcal L_2$ for a current completed linkage. Each $\mathcal L_i$ has order $p$ and avoids $T_i$. Each member of $\mathcal L_1$ meeting $F$ had its $D$-segment prepended to a distinct suffix. Since $F\subseteq U$ now, these suffixes must all have been released. Consequently fewer than $R$ members of $\mathcal L_1$ meet $F$.

\subsection{Finding an extension while preserving the linkage}
\begin{lemma}\label{rec:ordered}
Let $G$ have an $(A,B)$-linkage of order $b$. Let $X=\{v_1,\cdots,v_N\}$ be nonempty and ordered as indicated, and let $R_0,P_0\subseteq X$. Call the vertices of $R_0$ seeds. Suppose each nonseed in $X$ has at least $2b+1$ earlier out-neighbors in $P_0$, and each vertex of $X$ has at least $d_X>b$ out-neighbors in $X\setminus P_0$. Then there exist an $(A,B)$-linkage of order $b$ and a nonempty $Y\subseteq X\setminus P_0$ with $\delta^+(G[Y])\geq d_X-b$ such that each linkage dipath meets $Y$ in at most one segment. Moreover, each $v\in Y$ can reach a seed by a dipath whose vertices other than $v$ lie in $P_0$ and avoid the linkage.
\end{lemma}
\begin{proof}
As in Lemma \ref{lem:local}, take a minimum-cost integral flow of value $b$ with unit vertex capacities and capacity $b+1$ on all other arcs, discard circulations and use residual potentials $\pi$. Give $v_i$ cost $c(v_i)=3^{N-i}$ if $v_i\in P_0$ and zero otherwise. Vertices outside $X$ have cost one. Thus $\pi(y^-)\leq\pi(x^+)$ on each arc $xy$ of $G$, with equality on used arcs. At a used vertex $y$ we have $\pi(y^+)-\pi(y^-)\geq c(y)$, with the reverse inequality at unused vertices.

Let $\alpha=\min_{v\in X}\pi(v^+)$ and $Y=\{v\in X\setminus P_0:\pi(v^+)=\alpha\}$. For any vertex attaining the minimum, each out-neighbor $y\in X\setminus(P_0\cup Y)$ satisfies $\pi(y^-)\leq\alpha<\pi(y^+)$. Such a vertex has cost zero, so must be used. Each flow dipath has at most one such increase. This proves nonemptiness and the degree bound. Between visits to $Y$ the potential stays at $\alpha$, so only vertices of $Y$ occur.

If $v\in Y$ is a seed, use the one-vertex dipath. Otherwise, starting at $v$, move to earlier unused out-neighbors in $P_0$ until reaching a seed. If $B_0$ is the cost already incurred, the current vertex $x$ satisfies $\pi(x^+)\leq\alpha+B_0$, since an unused choice $y$ has $\pi(y^+)\leq\pi(x^+)+c(y)$. Each candidate costs more than $B_0$, a sum of distinct smaller powers of three. Thus every used candidate satisfies $\pi(y^-)\leq\alpha+B_0$, $\pi(y^+)\geq\alpha$ and $\pi(y^+)-\pi(y^-)>B_0$. On any flow dipath the potential after a second such vertex exceeds $\alpha+B_0$, excluding a third. Hence at most $2b$ candidates are used, and the strictly decreasing indices ensure termination.
\end{proof}

For $v\in F$ put $a_i(v)=|N^+(v)\cap V(T_i)|$ for $i=1,2$. Let $x=(t/L)^{1/3}$, $H_0=31Lx$, $H_*=\ceil{H_0}$ and $\theta=\ceil{12\sqrt{L(t+\ln L)}}$. Start with $X=F$. We make the following tests only when $2H_0\leq m-1$. In this case $x<1/62$, $L\geq62^3$ since $t=Lx^3\geq1$, and $\theta<D_*$ since $t/L<62^{-3}$ and $(\ln L)/L<0.001$.

Consider the levels $h=2^jH_*$ for nonnegative integers $j$ with $h\leq m-1$, in decreasing order. Let $J_0$ be their number. We have
\begin{equation}\label{tests}
       (2J_0+1)\theta\leq H_0.
\end{equation}
Indeed $J_0\leq1+\log_2(1/(31x))$. Put $y=\ln(1/(31x))$ and $a=1+3\ln31$. Then $(t+\ln L)/(Lx^2)=x(1+(\ln t+3\ln(1/x))/t)\leq x(1+3\ln(1/x))$ by $\ln t\leq t-1$. Thus $\theta/(Lx)\leq12\sqrt{(a+3y)/31}\,e^{-y/2}+x^2$. Since $3/(2a)<0.133$ and $\sqrt{1+3y/a}\leq e^{3y/(2a)}$, we have $(2J_0+1)\theta/(Lx)\leq(12\sqrt{a/31}+31^{-2})(3+2y/\ln2)e^{-0.367y}<31$, where the middle expression attains its maximum at $y=1/0.367-3(\ln2)/2$.

At a level $h$ test $i=1,2$ in order. Mark as seeds all $v\in X$ with $a_i(v)\geq h$. Then mark one vertex at a time whenever it has at least $\theta$ out-neighbors among the vertices already marked. Stop with success if all vertices are marked. Otherwise replace $X$ by the nonempty unmarked set and continue. Every failure costs each surviving vertex fewer than $\theta$ out-neighbors in $X$, and ensures $a_i(v)<h$ on the surviving set. At every test, both $a_i(v)<2h$ for surviving $v$, by the last higher level or by $|T_i|\leq m-1$ at the highest level.

If a test succeeds, order $X$ by the marking, seeds first. We claim there is a subset $P_0\subseteq X$ such that each nonseed has at least $2p+1$ earlier out-neighbors in $P_0$, while each $v\in X$ retains at least $\min\{D_*,|N^+(v)\cap X|\}-\theta$ out-neighbors in $X\setminus P_0$. Choose each vertex independently with probability $0.9\theta/D_*$. For each nonseed fix $\theta$ earlier out-neighbors. The number chosen among them has mean $\mu=0.9\theta^2/D_*\geq4.8(t+\ln L)$ since $D_*\leq27L$. The probability of choosing at most $2p$ is bounded by that of choosing at most $2t$. By the Chernoff bound the latter is at most $\exp(-\mu+2t(1+\ln(\mu/(2t))))$. As the exponent decreases for $\mu>2t$, using $\ln(1+u)\leq u/2+0.194$ for $u\geq0$ gives an upper bound of $L^{-3.8}$. Indeed, take $u=(\ln L)/t$ and note that $2(1+\ln 2.4+0.194)<4.8$.

For each vertex fix a list of $\min\{D_*,|N^+(v)\cap X|\}$ out-neighbors in $X$. The number chosen from the list is dominated by a binomial variable with $D_*$ trials and mean $0.9\theta$. By the upper tail Chernoff bound with relative deviation $1/9$, the probability of choosing more than $\theta$ is at most $\exp(-\theta/200)\leq L^{-3.8}$, since $\theta\geq12\sqrt{L\ln L}$ and $L\geq62^3$. The sum of all failure probabilities is at most $56L^3L^{-3.8}<1$. This proves the claim.

\subsection{The remaining reductions}
\noindent{\it Step II.} Suppose the tests were omitted or none succeeded. Put $B_*=\min\{m-1,62Lx\}$. For each $v\in X$ we have $|N^+(v)\cap(X\cup V(T_1))|\geq d-3t-B_*$. If the tests were omitted, use \eqref{F} with $|T_2|\leq m-1$. Otherwise $a_2(v)<H_*\leq H_0+1$ and hence $a_2(v)<H_0$ since $H_*=\ceil{H_0}$. Failures cost at most $2J_0\theta\leq H_0$, giving the bound by \eqref{F}.

Let $s$ be the number of members of $\mathcal L_1$ meeting $X$. Then $s<R$, so $s<\eta t$. Remove from $D$ all vertices belonging to any of the other $p-s$ members of $\mathcal L_1$ and denote the resulting set by $D'$. We have $X\subseteq D'$. The $D'$-segments of the $s$ members give a full linkage in $\Delta=\Gamma[D']$ with initial and terminal sets $I_1,J_1$. Moreover, $\delta^+(\Delta[X])\geq d-3t-B_*-(m-1)>2s$ by \eqref{deg}. Apply Lemma \ref{lem:local} to $(\Delta,I_1,J_1)$ with $q=s$, $c=1$ and $Y=X$. This yields a nonempty $Y'\subseteq X$ and a full $(I_1,J_1)$-linkage in $\Delta$. Its nonempty segments in $Y'$ form a linkage with initial and terminal sets $I,J$ and order $t'\leq s$. Each vertex of $Y'$ has lost at most $s$ out-neighbors in $X$. Use the instance on $\Delta[Y']$ with these terminals and external dipath $T_1$, where $t'\leq s<\eta t$, $m'=m$ and $d'=d-3t-s-B_*$. For a solution $P'$ let $Q=V(P')\cap Y'$. Applying Lemma \ref{lem:splice} in $\Delta$ to the full $(I_1,J_1)$-linkage with $Y'$ and no additional forbidden vertices, we have $\lambda_{\Delta-Q}(I_1,J_1)=s$. Now use Lemma \ref{lem:splice} with $\mathcal L_1$, $Y=D'$, this $Q$ and $Z=V(T_1)\cap V(\Gamma)$. Indeed $T_1$ avoided all of $D$ and $\mathcal L_1$ at the moment of departure. The result gives all $p$ dipaths in $\Gamma$ avoiding $P'$. Restore common terminals as in Step I.

\medskip
\noindent{\it Step III.} Suppose a test succeeded at $i,h$. In $\Gamma_i=\Gamma-(V(T_i)\cap V(\Gamma))$ we still have $\mathcal L_i$. By \eqref{F}, the preceding failures and $a_1(v),a_2(v)<2h$, each $v\in X$ has at least $d-3t-4h-2J_0\theta$ out-neighbors in $X$. Since $d\leq D_*$, the choice of $P_0$ and \eqref{tests} leave at least $d-3t-4h-(2J_0+1)\theta\geq d-3t-5h>p$ out-neighbors in $X\setminus P_0$. Apply Lemma \ref{rec:ordered} in $\Gamma_i$ with $b=p$, $d_X=d-3t-5h$ and the order given by the marking. This supplies a full $(A,B)$-linkage $\mathcal L$, a nonempty $Y\subseteq X\setminus P_0$ and extension dipaths to seeds. Let $I,J$ be the initial and terminal sets of the segments of $\mathcal L$ in $Y$. Use the instance on $\Gamma[Y]$ with these terminals and empty external dipath, where $t'\leq p$, $m'=m-h$ and $d'=d-4t-5h$. Indeed $\delta^+(\Gamma[Y])\geq d-3t-5h-p\geq d'$.

Let $P'$ solve this instance and let $v$ be its last vertex. Follow the dipath $R_v$ from $v$ to a seed $u$ given by Lemma \ref{rec:ordered}. From $u$ go to its first out-neighbor on $T_i$, then follow $T_i$ to the end. Since $a_i(u)\geq h$, this suffix has order at least $h$. The result is a dipath of order at least $m$, as $V(R_v)\setminus\{v\}\subseteq P_0$, $Y\cap P_0=\emptyset$ and $T_i$ is disjoint from $X$. Use Lemma \ref{lem:splice} in $\Gamma$ with $\mathcal L$, this set $Y$, $Q=V(P')$ and $Z=(V(R_v)\setminus\{v\})\cup(V(T_i)\cap V(\Gamma))$. The set $Z$ avoids $\mathcal L$ by construction. Hence the entire extended dipath avoids a full linkage of order $p$. Its possible external part is a suffix of $T_0$. Keep its last $m$ vertices and restore the common terminals.

\subsection{Accounting for the degree losses}
We use $\Phi$ in \eqref{pot:definition} and estimate $D_*-d+\Phi(t)+5m$. In Step I, concavity gives $\Phi(t)-\Phi(t')\geq\Phi'(t)(t-t')\geq2t$, which pays for the decrease in $d$. In Step III the expression increases by at most $4t\leq h/100$, since $t'\leq t$, $t=Lx^3$, $h\geq31Lx$ and $x<1/62$. The sum of these increases is at most $(m_0-1)/100$.

In Step II we have $t'\leq s<\eta t$. As $3+(1+c_1)\eta\leq3+2(1+c_1)/c_1<c_1$, the linear part of $\Phi(t)-\Phi(t')$ is at least $3t+s$. It remains to show that the other part is at least $B_*=\min\{m-1,62Lx\}$. This is immediate for $\rho=0$. For $\rho>0$ put $w=(L\rho^3/t)^{1/8}$. Then $\Phi'(t)=c_1+(c_2/8)\rho^{-2}w^7$ and $\eta\leq u(w)=2/(c_1+(c_2/8)w^7)$. As $Lx=L\rho w^{-8/3}$, it suffices to prove
\begin{equation}\label{pot:ineq}
 \frac{c_2}{w}\bigl(1-u(w)^{1/8}\bigr)\geq\min\{1,62w^{-8/3}\}.
\end{equation}
Indeed, the decrease in the second term of \eqref{pot:definition} is at least $L\rho$ times the left side, while $B_*$ is at most $L\rho$ times the right side.

For $0<w\leq62^{3/8}<5$, inequality \eqref{pot:ineq} is equivalent to $P(w)=(c_1+(c_2/8)w^7)(1-w/c_2)^8\geq2$. On $[0,5]$ the derivative of $P$ has the sign of $g(w)=(c_2/8)(7-15w/c_2)w^6-8c_1/c_2$. The function $g$ increases up to $2c_2/5$ and then decreases, with $g(1.02)<0<g(1.04)$. Thus the minimum of $P$ is attained in $[1.02,1.04]$ or at $5$. In the interval, $P(w)\geq(c_1+(c_2/8)(1.02)^7)(1-1.04/c_2)^8>2.04$, and $P(5)>19$. For $w\geq62^{3/8}$ the ratio of the two sides of \eqref{pot:ineq} is increasing, since it equals $(c_2/62)w^{5/3}(1-u(w)^{1/8})$. This proves \eqref{pot:ineq}, so Step II does not increase our expression.

Finally, $c_2\rho^{5/8}\leq1.58+6.99\rho$, since the maximum of $c_2\rho^{5/8}-6.99\rho$ is $(3c_2/8)(5c_2/(8\cdot6.99))^{5/3}<1.58$. As $t_0\leq L$, at every stage we obtain $D_*-d+\Phi(t)+5m\leq\Phi(t_0)+5m_0+(m_0-1)/100\leq (c_1+1.58)L+5m_0+7(m_0-1)\leq D_*$.

These estimates apply to every initial sequence of reductions. Thus \eqref{deg} holds initially and after each reduction for which it held at the start. The reductions strictly decrease $t+m$, and the operations within each instance also terminate. Reversing the reductions gives the desired dipath.
\end{proof}

\begin{proof}[Proof of Theorem \ref{linkage}]
If the theorem fails, apply Theorem \ref{finite} with $L=p$, $m_0=m$ and $t_0=t$ to the digraph and terminal sets in Lemma \ref{lem:compression}. This is possible by \eqref{eq:order}. The resulting dipath contradicts the conclusion of that lemma.
\end{proof}
\section*{Declaration on the Use of AI}
\noindent
The authors used models in the GPT-6 series to assist in developing proof strategies,
checking proofs, and improving the exposition. The authors take full responsibility
for the content of the paper.

\end{spacing}
\end{document}